\documentclass[11pt]{amsart}
\usepackage{amssymb,microtype}
\usepackage[hidelinks,pdfencoding=auto,
  pdftitle={Period loci, Hodge classes and dyadic monodromy},
  pdfsubject={A conditional comparison of the Tate and Hodge conjectures},
  pdfauthor={Yutong Zhang and Yaoran Yang}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\dR}{\mathrm{dR}}

\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\MT}{MT}
\numberwithin{equation}{section}
\newcommand{\papersubtitle}{A conditional comparison of the Tate and Hodge conjectures}
\title[Period loci and dyadic monodromy]{Period loci, Hodge classes\\
  and dyadic monodromy\\[5pt]\normalfont\small\papersubtitle}
\author{Yutong Zhang}
\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}
\date{December 13, 2026}
\begin{document}

\begin{abstract}
Fix a codimension $p$. Under the arithmetic hypotheses
\textup{(A1)--(A2)}, surjectivity of the $2$-adic cycle class map
onto Galois invariants in codimension $p$ for all smooth projective
varieties over number fields implies the rational Hodge conjecture
in codimension $p$ over $\C$. Under the same hypotheses we prove
that the projected Hodge loci
of smooth projective families over $\overline{\Q}$ are defined over
$\overline{\Q}$ and that the $2$-adic realization of a rational
Hodge class on a smooth projective variety over a number field
has finite Galois orbit after the corresponding Tate twist.
Under the additional hypothesis \textup{(A3)}, we identify the
$\overline{\Q}$-Zariski locus of the comparison isomorphism of a compatibly
presented geometric system over a number field with its orbit
under the connected $2$-adic monodromy group in its rational form.
We obtain descent for the corresponding loci of Hodge classes in
the de Rham bundle. In all codimensions together, the cycle class
surjectivity above is then equivalent to the rational Hodge
conjecture over $\C$ together with a period dimension formula.
\end{abstract}
\maketitle

\section{Two comparison problems}

Write $k=\overline{\Q}\subset\C$. Fix a codimension $p$.
For a number field $E\subset\C$ and a smooth projective
$Y/E$, consider surjectivity of
\begin{equation}\label{cycle2}
 \mathrm{CH}^p(Y)\otimes_{\Z}\Q_2
 \longrightarrow
 H^{2p}_{\mathrm{\acute et}}(Y_{\overline E},\Q_2(p))
 ^{\operatorname{Gal}(\overline E/E)} .
\end{equation}
Surjectivity of \eqref{cycle2} is the cycle class form of the
Tate conjecture at $2$ in codimension $p$.

\begin{theorem}\label{thm:mainH}
Under \textup{(A1)--(A2)} below, surjectivity of \eqref{cycle2}
for every such $E,Y$ in codimension $p$ implies that every
rational Hodge class of codimension $p$ on any smooth projective
complex variety is algebraic.
\end{theorem}

Given a smooth projective $X/\C$ and a rational Hodge class
$v$ on $X$, we construct a morphism
$i:X\to Y_\C$ and a rational Hodge class $w$ on $Y_\C$ of the
same codimension with $v=i^*w$, where $Y$ is smooth and projective
over a number field. The dimension of $Y$ may exceed that of $X$.
The construction uses descent of projected Hodge loci, the
geometric case on the base of \cite[Conjecture~1.5(a)]{KOU},
and the invariant cycle argument of Voisin \cite{Voisin} for the
question of Maillot and Soul\'e. We show that the $2$-adic
realization of $w$ is fixed over a finite extension. Surjectivity of
\eqref{cycle2} over this extension gives the result
(Corollary~\ref{cor:HLTate}).

Let $C$ denote the Betti-to-de Rham comparison isomorphism.
Theorem~\ref{orbit} identifies the complexification of its
$k$-Zariski locus with $C J_\C$, where $J$ is the rational form
of the identity component of the $2$-adic algebraic monodromy group.
One inclusion follows from \cite[Theorem~7.3]{Mon}. For the reverse
inclusion we prove that the de Rham image of an arithmetically
stable rational hyperplane is defined over $k$. We compare two
filtrations on the same quotient at two sets of conjugate points
approaching a common limit at different rates. Subtraction cancels
the contribution of the Hodge filtration.
Corollary~\ref{dRBcycle} identifies the potentially invariant
$2$-adic classes with the scalar extension of the de Rham--Betti
classes. The equivalence in Theorem~\ref{equiv} also uses the
dimension of the period locus.

We take the results of \cite{Mon} listed in
Section~\ref{sec:compare} as hypotheses. The general comparison
and monodromy theorems used here lie outside the scope of the
formal statements listed in \cite{Scope}.

\section{Arithmetic inputs}\label{sec:compare}

We write $K$ for the scale denoted by $k$ in \cite[Section~4]{Mon}.
A subpower bound is a bound of the form $K^{o(1)}$. A rational vector
or matrix is small if the numerators and denominators of its entries
in lowest terms have subpower bounds. A rational subspace has
subpower height if it has a small basis in lattice coordinates.
A packet is a set of complex embeddings of
one number field. Its mass is its cardinality divided by the
absolute degree of that field. We say that a polynomial in a fixed number of variables
has low bit size if its degree, number of coefficients, absolute
logarithmic coefficient heights and the degree of a common coefficient
field are subpower. For instance, the integer $K$ has low bit size
but is not small.

Let $W/k$ be smooth, affine and irreducible, with a point $x\in W(\C)$
generic over $k$. Fix a regular function $f$ transcendental at $x$
and include it in a closed affine embedding. A marking identifies the
Betti fibers locally on a simply connected neighborhood of $x$.
We use the following hypotheses from \cite{Mon}. In each application
the common spreading for the prescribed comparisons is fixed before
the arithmetic image is formed.
\begin{enumerate}
\item[(A1)] In the construction of \cite[Section~4, Lemmas~4.1
and~4.2]{Mon} there is a sequence of integer scales $K\to\infty$.
At each scale there is a smooth geometrically integral component
$Z/E$ over a number field, both depending on $K$, with a map
$b:Z_k\to W$ and an analytic sheet $S\subset Z(\C)$ on which
$f\circ b$ is submersive and
\[
 \sup_{p\in S}\|b(p)-x\|=o(e^{-cK})\qquad(c>0).
\]
There is a fixed $\gamma<1$ such that for any sequence of
polynomials of low bit size in the affine coordinates of $W$,
every nonzero value on $S$ has modulus at least $e^{-K^\gamma}$
for all sufficiently large $K$. The same bound holds for the
nonzero roots in the last variable of the polynomials on the
base polydisk of \cite[Lemma~4.1]{Mon}.
A further fixed spreading consists of shrinking $W$, enlarging
the fixed field of definition and taking a finite \'etale cover
with a chosen lift of $x$. Use the geometric component containing
the lifted sheet, adjoining its field of definition as in
\cite[Section~4.2]{Mon}. Its arithmetic fundamental group gives
the arithmetic image. The coarse sheet and a path joining the
two sheets lift in the same local marking.

For a connected finite \'etale marking cover of degree $D'$,
the return estimate gives a single closed point and a packet of
embeddings over the chosen base embedding for each prescribed
lift of $S$. Write $H$ for the height of its image on the fixed
spread and $\delta$ for the least of the absolute packet masses. Then
$(1+H+\log K)/\delta\le D'K^{\alpha_0}$ for a fixed
$0<\alpha_0<1$. Enlarging the field of the point uses all lifts
of the embeddings.
\item[(A2)] Assume \cite[Theorems~5.2, 5.5, 6.1 and
Proposition~7.1]{Mon} in their stated settings. For the orbit
estimate on a lattice $\Lambda$, the Hodge case of
\cite[Theorem~5.5]{Mon} must apply on the chosen spread to a
Tate twist of its dual with nonnegative Hodge indices.
For any small integral vector in $\Lambda$, the $\Q_2$-span of
its arithmetic translates then has a small rational basis.
Their $\Z_2$-span has subpower index in its saturation in
$\Lambda\otimes\Z_2$. We use the size, stability, functoriality
and residue formulas of Theorem~5.2 and the simultaneous
comparison of Theorem~5.5 for a finite list of measurements,
including quotients of the underlying finite groups.
\item[(A3)] For the period statements we also assume the
one-variable approximation estimates of
\cite[Section~2, in particular Proposition~2.1(ii) and
Lemmas~2.4--2.6]{Mon}, the fixed orbit bound with rational
descent of \cite[Theorem~7.3]{Mon}, and the product decomposition
and restriction rules in \cite[Lemma~9.1 and Section~9.2]{Mon}.
These are used in Sections~\ref{sec:diff}--\ref{sec:equiv}.
\end{enumerate}

A \emph{compatible presentation} in the sense of
\cite[Section~8.1]{Mon} is a subquotient of a finite direct sum
of tensor products of Tate objects and cohomology of smooth
quasi-projective varieties or pairs $(Z,D)$ with $D$ a smooth,
possibly disconnected divisor on a smooth quasi-projective $Z$. On a common spread the subobjects
are rational subvariations of mixed Hodge structure, horizontal
algebraic de Rham subbundles with the induced filtration, and
arithmetic $2$-adic local subsystems identified by comparison.
The auxiliary decreasing filtration $F$ is algebraic on the
de Rham bundle and satisfies Griffiths transversality
$\nabla F^j\subset F^{j-1}\otimes\Omega^1$. Arithmetic transport
acts on the finite group maps used to measure $F$.
In \cite[Theorem~5.5]{Mon} the fixed field contains $\sqrt{-1}$.
The packets extend its chosen embedding, and the images of the
algebraic points converge uniformly to the chosen lift of the
generic point. For $0<\alpha<1$ the required height and exponent
conditions are
\[
  1+H+\log K\le\delta K^\alpha,\qquad
  \max\{7/10,(1+\alpha)/2\}<\beta_-<\beta_+<1 .
\]
In the terminology of \cite[Section~5.1]{Mon}, a band of $m$
binary digits for a lattice $\Lambda$ uses the group
$(\Lambda/2^m\Lambda)^{\oplus 2}$, corresponding to the real
and imaginary coordinates. Digit $j$ has position
$j\log(2)/\log K$. A measurement is the limiting size of a
state obtained by finitely many of the operations of that section.
Under grading by a subgroup, the size of a state is the sum
of the sizes of its subgroup and quotient residues. We write $f_!$ for
pushforward along a group homomorphism
$f$. It preserves order and joins and is the quotient residue
when $f$ is surjective.

We take limits along a fixed nonprincipal ultrafilter on the
sequence of scales under consideration, passing first to the
subsequence in question in a proof by contradiction. The list
of measurements and the number of operations are bounded
independently of $K$, as are the band endpoints and the number
of packets. The group maps may depend on $K$. They are prescribed
before the embeddings are selected and transported to each
embedding through the finite \'etale fibers.
Theorem~5.5 of \cite{Mon} gives one embedding per packet, a
common sequence of exponents $\beta$ tending to a generic point
of $(\beta_-,\beta_+)$, and a grid at each selected embedding.
The limit of each prescribed measurement is the same in all packets.

\section{Hodge loci on the base}\label{sec:HL}

We use \textup{(A1)--(A2)} with $k=\overline{\Q}\subset\C$.
Let $T/k$ be smooth and quasi-projective. Consider a polarizable
integral variation $U$ of pure weight zero coming from smooth
projective families over $T$, allowing Tate twists, direct sums,
duals and tensor products. We discard torsion in integral
cohomology. We may also use subquotients with the compatible
realizations of \cite[Section~8.1]{Mon} and algebraic Hodge filtration
over $k$. In particular we have the variation dual to
$R^{2p}f_*\Q(p)$ for a smooth projective family $f$.

On a simply connected analytic chart about $x\in T(\C)$ choose
a nonzero flat section $e$ of the dual integral local system.
In a Betti marking we regard $e$ as a row and write $G$ for
the Hodge filtration of $U$. The local Hodge locus of $e$ is
\[
             L(e)=\{z:e(G_z^1)=0\}.
\]
Indeed $e$ is real and the dual has weight zero, so this condition
is equivalent to $e$ having type $(0,0)$. Clearing denominators
allows any rational row. A finite collection of rows can be treated
as one row on a direct sum.

\begin{theorem}\label{thm:HL}
Assume \textup{(A1)--(A2)}. Every irreducible component of a
Hodge locus of the above variations, projected to the base $T$,
is defined over $k$. In particular, an isolated point of $L(e)$
belongs to $T(k)$.
\end{theorem}

For the assertion on the base we may work with the ambient
pure geometric variation. Indeed, for a subquotient $P/P_0$
of a polarizable pure variation $A$, a flat polarization
identifies $P/P_0$ with $P\cap P_0^\perp$. Its restriction to
each subvariation is nondegenerate. Extend the row by zero on
the orthogonal complement of this summand in $A$ and clear
denominators. The local Hodge locus is unchanged, also on every
smooth slice. Relative Poincar\'e duality realizes duals by
Tate twists of cohomology, componentwise in each relative
dimension. Thus the geometric presentations used below pull
back to the required bases.

\subsection{A lower bound without a Hodge substructure}

Fix a sufficiently large band $[-R,R]$ and use one grid within
each packet. For a lattice $V$ of weight zero write $X=L(V,F;G)$
for the state of \cite[Theorem~5.2]{Mon}. Its active filtration
$F$ is the auxiliary filtration in Betti coordinates and its
dormant filtration $G$ is the Hodge filtration in the comparison
theorem. The size formula itself holds for arbitrary exhaustive
separated decreasing filtrations in the fixed range. With
$h(F)=\sum_j j\dim\operatorname{gr}^j_F$, it reads
\begin{equation}\label{eq:HLsize}
 \operatorname{size} X=2R\dim V+2\eta h(F)+2(1-\eta)h(G),
 \qquad 0<\eta_0\le\eta\le1 .
\end{equation}
Here $\eta$ is the active length of the grid and $\eta_0$ depends
only on $\beta_+$. For varying filtrations we take the indicated
limits. A small integral map $f$ preserving both filtrations
induces an arrow $X\to Y$, that is, $f_!X\le Y$.
Taking $f$ to be the identity gives monotonicity in each filtration.
The quotient state is computed by the image filtrations when
the rational kernel has subpower height and each filtration admits
a simultaneous frame with the kernel satisfying
\cite[Theorem~5.2(4)]{Mon}. The two frames may differ.
In weight zero, bounded matrices and inverses suffice.

\begin{lemma}\label{lem:HLlower}
Let $V$ be a fixed lattice, $G$ a fixed pure Hodge filtration
of weight zero on it, and $e\in V^\vee$ a nonzero integral row.
Take the two-step filtration
\[
       F^0=V_\C,\qquad F^1=\ker e_\C,\qquad F^2=0.
\]
Let $B_K\subset\ker e_\Q$ be rational subspaces of subpower
height and codimension $q$ in $V_\Q$, with real limit $B$ in
the Grassmannian. Write $\pi_K$ for the quotient by $B_K$,
using the saturated lattice. Then
\[
 \operatorname{size}\big((\pi_K)_!L(V,F;G)\big)
                       \ \ge\ 2Rq+2\eta_0(q-1).
\]
\end{lemma}

\begin{proof}
Let $Q_\infty=V_\R/B$ and let $D$ be the image filtration of
$G$ on $Q_{\infty,\C}$. Choose $N\ge1$ bounding the absolute
values of the Hodge indices. Opposedness gives
$G^j+\overline{G^{1-j}}=V_\C$. Summation by parts yields
\[
 h(D)=\sum_{j=1-N}^N\dim D^j-Nq
     =\sum_{j=1}^N\big(\dim D^j+\dim D^{1-j}-q\big)\ge0 .
\]
Indeed the quotient by the real subspace $B$ commutes with
conjugation, so $D^j+\overline{D^{1-j}}=Q_{\infty,\C}$.
Each summand is therefore nonnegative.

Lift an adapted basis of $D$ to vectors $v_1,\ldots,v_q$
in $V_\C$, choosing $v_i\in G^{a_i}$ for a basis vector of
index $a_i$. For $j>-N$ take $G'^j$ to be the span of those
lifts with $a_i\ge j$. Put $G'^j=V_\C$ at $j\le-N$.
Then $G'\subseteq G$ stepwise. Together with an orthonormal
basis of $B_{K,\C}$, the lifts give a frame with uniformly bounded
matrix and inverse for large $K$, since their images form a
basis modulo the limiting kernel. It exhibits $G'$ and the
kernel. For $F$ and the kernel take a separate orthonormal
frame using $B_{K,\C}\subseteq\ker e_\C$. Thus the residue rule
applies to the state with flags $F,G'$. Their images modulo
$B_K$ have index sums $q-1$ and $h(D)$, respectively.
Monotonicity and \eqref{eq:HLsize} give the lower bound
$2Rq+2\eta(q-1)+2(1-\eta)h(D)$, which proves the assertion.
\end{proof}

\subsection{The arithmetic orbit of a dual Hodge class}

Fix $x\in L(e)$. Adjoin the constant summand $\Q(0)$ to $U$,
replacing $e$ by $(e,1)$ and retaining the notation $U,e$.
This preserves the Hodge condition. An arithmetic action
preserving the line of the new row fixes the row, by its last
coordinate. Let $V$ be the marked Betti lattice. Write $T_0$
for a smooth affine open of the $k$-Zariski closure of $x$
in $T$ containing $x$. Shrink $T_0$ about $x$ so that the
de Rham bundle has an algebraic frame over $k$. Write $C(z)$
for the Betti-to-de Rham matrix in this frame and the local marking.

If $x\notin T(k)$, take the $k$-Zariski closure of $(x,C(x))$
in $T_0\times\GL(V)_k$ and choose a smooth affine open $W$ of
this closure containing that point $\tilde x$. The point
$\tilde x$ is generic over $k$. If $x\in T(k)$, use instead
$(x,C(x),u)$, where $u$ is transcendental over $k(C(x))$,
and take for $W$ a smooth affine open of the $k$-closure
containing this triple $\tilde x$. For \textup{(A1)} choose a regular function on
$T_0$ transcendental at $x$ in the first case and the coordinate
$u$ in the second. In the first case submersivity of the pulled-back
function on the sheet forces its image in $T$ to have positive
dimension.

Pull back $U$ to $W$. Let $\sigma$ be the matrix coordinate
on $W$. On the de Rham side prescribe
\begin{equation}\label{eq:HLflag}
        F^0=U_{\dR},\qquad
        F^1=\sigma(\ker e),\qquad F^2=0 .
\end{equation}
Griffiths transversality holds since $F^0=U_{\dR}$ and $F^2=0$.
The equality $\sigma(\tilde x)=C(x)$ gives
$C(x)^{-1}F^1_{\tilde x}=\ker e_\C$. Thus in Betti coordinates
$e$ annihilates the first steps of both the active filtration
at $\tilde x$ and the dormant filtration $G_x$.

Apply \textup{(A1)} on $W$. Choose $N$ so that the Hodge
indices of $U(-N)$ are nonnegative. Fix a single spreading for
\cite[Theorem~5.5]{Mon} applied to $U(-N)$ with its Hodge
filtration and to $U$ with \eqref{eq:HLflag}. The first
comparison is the one required by \cite[Theorem~6.1]{Mon} for
the contragredient action on $V^\vee$, whose orbit of $e$ is
$e\Gamma_K$ in the notation below.
Let $Z_K$ denote the resulting smooth geometrically integral
component over its number field and $\Gamma_K$ its arithmetic
image on $V\otimes\Z_2$. For a constant system coming from
a variety over a number field, include its original field
and all defining data before making this construction.

\begin{lemma}\label{lem:HLorbit}
For every sufficiently large scale in this construction
$\Gamma_K$ fixes $e$.
\end{lemma}

\begin{proof}
By \cite[Theorem~6.1]{Mon}, the span of $e\Gamma_K$ over
$\Q_2$ is $D_K\otimes\Q_2$ for a rational space
$D_K\subset V_\Q^\vee$ of subpower height, and the
$\Z_2$-span has subpower index in its saturation. Set
$B_K=D_K^\perp$, also of subpower height by elimination.
Since $e\in D_K$, we have $B_K\subseteq\ker e_\Q$.
If the assertion fails infinitely often, the last coordinate
of $e$ shows that we can pass to a sequence with
$q=\dim D_K\ge2$ fixed. Pass further to a sequence on which
the real kernels have a limit.

We bound the size of the quotient by $B_K$ in the original
marking by $2Rq$. As in \cite[proof of Theorem~7.3]{Mon}, we
first take a quotient of the finite groups and then subdivide
the band. This construction applies to $B_K$ regardless of
its position relative to the Hodge filtration.
Let $M=\sum_{g\in\Gamma_K}\Z_2eg$ and
$Q_K=V/(V\cap B_K)$, with projection $\pi_K$.
Since $V\cap B_K$ is saturated,
$M^{\mathrm{sat}}=Q_K^\vee\otimes\Z_2$ inside $V^\vee\otimes\Z_2$.
Choose $q$ rows $e_i=eg_i$ whose images form a basis of $M/2M$.
They form a $\Z_2$-basis of $M$ by Nakayama's lemma.
Keeping $\Gamma_K$ fixed, take the connected marking cover
corresponding to its action modulo $2^m$, where
$m=\lfloor\epsilon\log_2 K\rfloor$.
For $r=\operatorname{rank} V$ choose $\epsilon>0$ with
$\alpha_0+\epsilon r^2<\alpha<1$, where $\alpha_0$ is from
\textup{(A1)}. The marking cover has degree at most
$2^{mr^2}$. The return estimate supplies packets $0,i$
for the original marking and the $g_i$-markings, with the
height-to-mass ratio at most $K^\alpha$. Use the exponent
range of \cite[Theorem~5.5]{Mon} for this $\alpha$.

On the full band put $X=L(V,F;G)$ at the packet point and
$X_Q=(\pi_K)_!X$. The kernel lattice is saturated and stable
after completion at two, so this quotient instruction transports
at full depth. Subdivide the band into a bounded number of
subbands $J$ of at most $m$ digits as in
\cite[Proposition~7.1]{Mon}. On a subband of $j\le m$ digits
transport to packet $i$ acts on rows by right multiplication
by $g_i^{-1}$ modulo $2^j$. Thus $e_i$ induces the row $\bar e$
of $e$ on the transported quotient. Prescribe all row-image
sizes on these subbands in one application of
\cite[Theorem~5.5]{Mon}. In the local marking the two filtrations
vary analytically. The fine-sheet error is $o(e^{-cK})$ for
every fixed $c>0$, hence smaller than both $e^{-C_0K}$ and
$\exp(-\epsilon K^\beta)$ for large $K$. By
\cite[Theorem~5.2(2)]{Mon} we may therefore use the filtrations
at $\tilde x$ and $x$, respectively.

Let $2^{a_1},\dots,2^{a_q}$ be the elementary divisors of
$M\subset M^{\mathrm{sat}}$. On a subband of $j$ digits the
joint kernel on the two real copies has order
\[
  2^{2\sum_{\nu=1}^q\min(j,a_\nu)}
     \le [M^{\mathrm{sat}}:M]^2=K^{o(1)} .
\]
Apply \cite[(5.1)]{Mon} on each subband, compare the prescribed
measurements, and then apply \cite[(5.2)]{Mon} in each packet.
Additivity under grading gives
\begin{align*}
 \operatorname{size} X_{Q,(0)}
 &\le\sum_{i,J}\operatorname{size}
                \big((e_i)_!X_{Q,(0),J}\big)\\
 &=\sum_{i,J}\operatorname{size}
                \big(\bar e_!X_{Q,(i),J}\big)\\
 &\le\sum_i\operatorname{size}\big(\bar e_!X_{Q,(i)}\big)
  =\sum_i\operatorname{size}\big(e_!X_{(i)}\big)
  \le 2Rq .
\end{align*}
For the last inequality the integral row $e$ on the original
lattice annihilates $C(x)^{-1}F_{\tilde x}^1$ and $G_x^1$.
It thus respects both filtrations with target a weight-zero
line with both indices zero.
The target has size $2R$ by \eqref{eq:HLsize}.

This contradicts Lemma~\ref{lem:HLlower} because
$q\ge2$. Thus $q=1$ eventually and the assertion follows.
\end{proof}

\subsection{From invariant cycles to the field of definition}

\begin{proof}[Proof of Theorem~\ref{thm:HL}]
Let $x$ be an isolated point of $L(e)$. Suppose that $x\notin T(k)$.
Lemma~\ref{lem:HLorbit} implies that $e$ is invariant under
the geometric monodromy of $Z_K(\C)$ at all sufficiently
large scales. The integral Betti action agrees after completion
at $2$ with the geometric action, and the lattice is torsion-free.
By the theorem of the fixed part
\cite[Corollary~4.1.2]{DeligneII}, the invariant subspace on
$Z_K(\C)$ is a constant subvariation of Hodge structure.
Indeed, relative Poincar\'e duality and the K\"unneth formula
realize the geometric tensor words, up to twists, as direct
summands of cohomology of smooth projective fiber products.
The fixed part assertion passes to these summands. Hence
\[
          d(z)=\sum_{a\ne0}\|e_z^{a,-a}\|_{\mathrm{Hdg}}^2
\]
is constant on the component when $e$ is continued from the
initial marking. Each Hodge component of $e$ in the fixed part
is flat, and so is the polarization. On the fine sheet the
initial value tends to zero by continuity at $x$.

Choose a closed coordinate ball about $x$ in the chart with
no other point of $L(e)$. On its boundary $d$ has a positive
minimum. The image of $Z_K$ in $T$ has positive dimension
since the chosen regular function is submersive on the sheet.
It cannot stay in this ball. Indeed the ball can be taken in
an affine open of $T$, and any nonconstant affine coordinate
on the image would then have bounded constructible image in
$\mathbb A^1(\C)$, which is impossible. A path from the sheet
to a point outside the ball exists by connectedness and
smoothness. Stop at its first boundary crossing. On the
projected path the original marking gives precisely the
continued $e$. Constancy contradicts the boundary minimum for
large $K$. This proves the isolated-point assertion.

For any irreducible analytic branch of $L(e)$, take the space of pairs
consisting of a point and an integral Hodge class of bounded
polarization norm, with bound at least the norm of $e$.
It is algebraic and finite over $T_\C$ by
\cite[Theorem~1.1]{CDK}. In the local marking, projection
identifies the germ at $(x,e)$ with the germ of $L(e)$.
Let $A$ be the irreducible component carrying the lifted
branch, and let $Y$ be its image. Finiteness gives
$\dim Y=\dim A$, the dimension of the chosen branch. Work on a smooth
open piece of the branch disjoint from the other local branches.
In an affine $k$-chart choose $\dim Y$ regular
functions over $k$ inducing local coordinates on that piece.
Such functions are obtained from an affine embedding by a
nonvanishing minor. Shrink the piece so that the coordinate
map is biholomorphic onto an open polydisk. Points over
$k$-valued tuples in the polydisk are isolated Hodge points
of the restriction to the corresponding smooth local slices
defined over $k$. The differentials are independent at the
selected points, so these points lie in the smooth loci of the
algebraic fibers. Applying the isolated-point assertion there
shows that these points are $k$-rational.
They are analytically dense on the piece, hence Zariski dense
in $Y$. Therefore $Y$ descends to $k$, as is seen by solving
the linear vanishing equations in each degree on the dense
set of $k$-points.
\end{proof}

\section{Arithmetic and geometric consequences}
\subsection{The arithmetic action at two}

\begin{corollary}\label{cor:HLnumber}
Assume \textup{(A1)--(A2)}. For a smooth projective variety
$X$ over a number field $E\subset\C$, the comparison image of
every rational Hodge class of codimension $p$ belongs to
\[
 H^{2p}_{\mathrm{\acute et}}(X_{\overline E},\Q_2(p))
                  ^{\operatorname{Gal}(\overline E/E')}
\]
for some finite extension $E'/E$.
\end{corollary}

\begin{proof}
Use the construction with $T=\operatorname{Spec}k$ and the
dual of the indicated cohomology, so the Hodge class, after
clearing denominators, is the initial row. Take the component
$Z_K$ at any sufficiently large scale, with field of definition
$E'\supseteq E$. For the system pulled back from $E$, the
arithmetic representation on $Z_K$ factors through
$\operatorname{Gal}(\overline E/E')$. The homomorphism from
the arithmetic fundamental group to this latter group is
surjective by geometric connectedness \cite[Exp.~IX, Th.~6.1]{SGA1}. The Betti
marking is constant. Lemma~\ref{lem:HLorbit} therefore gives
the asserted invariance.
\end{proof}

\subsection{Reduction to varieties over number fields}

\begin{corollary}\label{cor:MS}
Assume \textup{(A1)--(A2)}. For every smooth projective
$X/\C$ and every rational Hodge class $v$ of codimension $p$
on $X$, there are a smooth projective variety $Y/k$, a rational
Hodge class $w$ of codimension $p$ on $Y_\C$, and a morphism
$i:X\to Y_\C$ with $i^*w=v$. In particular the rational Hodge
conjecture over $\C$ reduces to the case of smooth projective
varieties over number fields.
\end{corollary}

\begin{proof}
We give the invariant-cycle argument of \cite[proof of Proposition~0.7 in the arXiv version]{Voisin}.
Spread $X$ to a smooth projective family $f:\mathcal X\to T$
over a smooth integral quasi-projective $k$-variety, with $X$
the fiber at $x\in T(\C)$ generic over $k$. This uses a finitely
generated field of definition inside $\C$. Apply
Theorem~\ref{thm:HL} to the dual of $R^{2p}f_*\Q(p)$, after
choosing $N\ge1$ with $Nv$ integral. The algebraic image
attached to a branch through $(x,Nv)$ is defined over $k$ and contains the
$k$-generic point $x$, so it equals $T_\C$. The branch has
dimension $\dim T$ by finiteness. Its germ in the smooth base
therefore contains a neighborhood of $x$. By analytic continuation
$v$ stays Hodge on the universal cover. Its monodromy orbit
lies in the positive definite real space of
type $(0,0)$ at $x$, has bounded denominator and fixed
polarization norm, and hence is finite.

The connected finite cover fixing $v$ is finite \'etale and
descends to $k$ by Riemann existence and invariance of the
geometric fundamental group under extension of algebraically
closed fields of characteristic zero \cite[Exp.~XII, Th.~5.1 and Exp.~XIII, Prop.~4.6(a)]{SGA1}. Replace the
family by this pullback and choose a smooth projective
compactification $Y/k$ of its total space by resolution.
For the inclusion of the chosen fiber into $Y_\C$, the global
invariant cycle theorem \cite[proof of Corollary~4.1.2]{DeligneII} identifies the image of
\[
 i^*:H^{2p}(Y_\C,\Q)(p)\longrightarrow H^{2p}(X,\Q)(p)
\]
with the invariants. The surjection onto that image splits
in polarizable rational Hodge structures, so $v$ has a
rational Hodge lift $w$. If $w$ is algebraic then its pullback
is algebraic, by functoriality of cycle classes for morphisms
of smooth varieties. Finally $Y/k$ has a model over a number
field. This proves the reduction.
\end{proof}

\begin{corollary}\label{cor:HLMT}
Assume \textup{(A1)--(A2)}. Let $X$ be smooth and projective
over a finitely generated field $E\subset\C$. Put
$H=\bigoplus_j H^j(X_\C,\Q)\oplus\Q(1)$ and let $G_2^\circ$
be the connected component of the Zariski closure of the
arithmetic action in Betti coordinates. Then
\[
                     G_2^\circ\subseteq\MT(H)_{\Q_2}.
\]
The same inclusion holds on each individual cohomology group.
\end{corollary}

\begin{proof}
In Corollary~\ref{cor:MS} applied to $X_\C$, use a spread with
function field $kE$ and the embedding $kE\subset\C$ defining
the generic point. The chosen lift to the finite cover is then
defined over a finite extension of $kE$. Hence the inclusion
$i$ of the fiber and the variety $Y$ descend to some finite
extension of $E$, since $kE/E$ is algebraic and the data use
only finitely many coefficients. After a further finite
extension, the Hodge lift $w$ is invariant at two by
Corollary~\ref{cor:HLnumber} applied to a number field of
definition of $Y$. Functoriality gives the same conclusion
for $i^*w$. This works also for every power of $X$.

After a finite extension we may separate the geometric components
$X_i$ of $X$. Put $d_i=\dim X_i$. Poincar\'e duality gives
\[
 H^b(X_i)^\vee\simeq H^{2d_i-b}(X_i)(d_i).
\]
Thus each tensor word in cohomology groups, their duals and Tate
lines is a direct sum of K\"unneth summands of groups $H^a(P)(r)$,
where $P$ is a product of components, with repetitions allowed.
The empty product is the spectrum of the base field.
These identifications commute with comparison and with the
arithmetic action over the enlarged field. Weight zero forces
$a=2r$. Each Hodge tensor is therefore fixed over some finite
extension by the preceding argument applied to these products.
The extension may depend on the tensor. In every case $G_2^\circ$
fixes it.

We write $\MT(H)$ for the Tannaka group of the category
of rational Hodge structures generated by $H$, acting on $H$
via the forgetful fiber functor. For this direct sum
of polarizable pure structures it is the pointwise stabilizer
of all rational Hodge tensors in tensor products of $H$ and
$H^\vee$ \cite[Section~3]{DeligneMT}. The Tate line is already
a summand. This proves the inclusion. Restricting the same
argument to tensor words in one cohomology group gives the
last assertion.
\end{proof}

\begin{corollary}\label{cor:HLTate}
Fix $p$ and assume \textup{(A1)--(A2)}. If \eqref{cycle2} is
surjective in codimension $p$ for every smooth projective variety
over every number field, the rational Hodge conjecture holds in
codimension $p$ for all smooth projective complex varieties.
\end{corollary}

\begin{proof}
For a Hodge class $v$ of codimension $p$, take $i$, $Y$ and
$w$ as in Corollary~\ref{cor:MS}. Choose a number field model
of $Y$ and enlarge the field by Corollary~\ref{cor:HLnumber}
so that the $2$-adic realization of $w$ is invariant.
Surjectivity in codimension $p$ on this model expresses it as a
$\Q_2$-linear combination
of cycle classes. Let $A$ be the rational span of the Betti
classes of those finitely many cycles. Compatibility of cycle
classes gives $w\otimes1\in A\otimes\Q_2$. The image of $w$ in
the rational quotient by $A$ is therefore zero. Thus $w$ is
algebraic, as is $i^*w$.
\end{proof}

\section{A difference formula for quotients}\label{sec:diff}

In this section we assume \textup{(A2)--(A3)}. In \cite[Theorem~5.2(4)]{Mon} the frame adapted to the dormant
filtration and the kernel must have subpower norm and inverse
norm in moving coordinates. For mixed weights, the rescaling of
coordinates can violate this bound even for a fixed Hodge
filtration and a fixed rational kernel. The splitting in
\cite[Lemma~9.1 and Section~9.2]{Mon} lets us cancel the
dormant term before applying the residue formula.

Fix the scale, grid and generic exponent conventions of
\cite[Section~5.2]{Mon}. Write $t=\exp(-K^\beta)$, and call
a frame $t$-tempered when its matrix and inverse have norm
$t^{-O(1)}$. Let $V$ be a rational vector space with a lattice
$\Lambda$ and increasing rational weight filtration. In a
weight-adapted lattice basis, moving coordinates rescale each
coordinate of weight $m$ by a factor comparable to $K^{m/2}$.
A frame with the $t$-tempered bound still satisfies it after
this change. For a flag $F$ put
$h(F)=\sum_j j\dim\operatorname{gr}_F^j$.
Let $B\subset V$ be a rational subspace and
$\pi:V\to Q=V/B$ the quotient, with quotient lattice
$\Lambda/(\Lambda\cap B)$. Denote the image filtration by
$(\pi F)^j=\pi_\C(F^j)$. Throughout we use one sufficiently
large band, the same grid for every flag being compared, and
the limiting sizes of \cite[Section~5.1]{Mon}.

\begin{lemma}\label{lem:diff}
Let $F_0,F_1$ be active flags and $G$ a common dormant flag,
with the bounds on indices fixed. Assume each $F_i$ admits
a $t$-tempered frame simultaneously adapted to $F_i$ and
$B_\C$. Then
\begin{align*}
 &\operatorname{size}\big(\pi_!L(V,F_1;G)\big)
     -\operatorname{size}\big(\pi_!L(V,F_0;G)\big)\\
 &\hspace{35mm}=2\eta\big(h(\pi F_1)-h(\pi F_0)\big),
\end{align*}
where $\eta$ is the active length of the grid.
For varying flags the right side is evaluated in the same
limit. No common frame bound for $G$ and $B_\C$ is required.
\end{lemma}

\begin{proof}
First suppose $B$ is coordinate in the weight-adapted basis.
Enlarge the fixed index range to $[-N,N]$ if needed, before
choosing the grid. Let $H$ have index $N$ on the coordinates
of $B$ and $-N$ on the others. For an active flag $F$ put
\[
             X=L(V,F;G),\qquad Z=L(V,H;H).
\]
In the full assignment interval of \cite[Section~9.2]{Mon},
the upper and lower endpoints place both indices at $N$ and
$-N$ respectively, with the given weight shifts. Write $B^+$
for the upper endpoint on the subspace and $Q^-$ for the
lower endpoint on the complementary coordinates. The product
description of $Z$ gives $Z|_B=B^+$ and $\pi_!Z=Q^-$.
The subgroup residue of $X\vee Z$ is therefore $B^+$, by
monotonicity and the upper bound on the entire assignment
interval. Also $\pi_!X\ge Q^-$ by the lower bound. As
pushforward preserves joins, $\pi_!(X\vee Z)=\pi_!X$.
Additivity under grading now gives
\begin{equation}\label{eq:diffjoin}
   \operatorname{size}(\pi_!X)
    =\operatorname{size}(X\vee Z)-\operatorname{size}(B^+).
\end{equation}
To compare \eqref{eq:diffjoin} for $F_1$ and $F_0$, apply
the lattice isomorphism of \cite[Lemma~9.1]{Mon} before the
weight shifts and restriction to a finite band.
The two factors of the assignment for $F,G$ have the form
$(A(F),D(G))$, by the four-entry construction in
\cite[Section~9.2, \emph{Construction and size of the flag state}]{Mon}.
The flags in this formula are written in moving coordinates.
Each factor incorporates both an orientation and its conjugate.
Joining with the assignment for $H,H$ thus gives
\[
            \big(A(F)\vee A(H),\ D(G)\vee D(H)\big).
\]
Lengths relative to the lower endpoint add across these
factors, by the valuation identity and their common meet
at the lower endpoint. The fixed weight shift followed by
restriction to a sufficiently large band preserves the lattice
operations and length differences on this entire interval,
as proved in that same subsection of \cite{Mon}.
Both the second factor and $\operatorname{size}(B^+)$ thus
cancel on subtraction.

Replace $G$ in both terms by the one-step flag concentrated
at zero. A coordinate frame adapted to $B$ in moving
coordinates is now a bounded simultaneous frame for this
dormant flag. The assumed active frames suffice for
\cite[Theorem~5.2(4)]{Mon}, so both quotient residues are
given by their image flags. In the size formula of
\cite[Theorem~5.2(1)]{Mon} the dimension and weight terms are
identical for the two quotients and the dormant index sum is
zero. Subtraction proves the formula for a coordinate kernel.

For general $B$, take a rational basis adapted to both the
weight filtration and $B$, clearing denominators to span a
sublattice $\Lambda'\subseteq\Lambda$ of fixed finite index.
Such a basis is obtained by successive extensions in the
intersections with the weight steps and then in the quotients.
The change of basis and its inverse preserve the weights, and
the $t$-tempered active bounds persist. Write $i$ for the
inclusion of lattices, $\bar i$ for the induced inclusion of
quotient lattices and $\pi'$ for the new quotient map. Both
indices divide $[\Lambda:\Lambda']$. Thus on the two copies of
any finite band the kernels and cokernels have orders at most
$[\Lambda:\Lambda']^2$, by elementary divisors.
Both pushforwards preserve size by \cite[Lemma~5.1]{Mon}.
For the states $X'$ and $X$ of the same filtrations on these
lattices, the inclusion gives $i_!X'\le X$. Equality follows
from the size formula and strict monotonicity of size. Hence
\[
       \bar i_!\pi'_!X'=\pi_!i_!X'=\pi_!X .
\]
The quotient sizes agree for each of $F_0,F_1$, so the calculation
on $\Lambda'$ proves the lemma.
\end{proof}

\section{Two rates of approximation and the period locus}\label{sec:HLdr}

We assume \textup{(A1)--(A3)}. We use the one-dimensional
approximation argument of
\cite[Section~2]{Mon} to find two sets of conjugates of a single
closed point. Both approach the same lift of $x$. The first rate
permits specialization of a filtration at $x$, while the second
controls a basis adapted to the filtration and a hyperplane.

\begin{lemma}\label{lem:HLpackets}
Let $x\in\C$ be transcendental. Fix a smooth geometrically
integral curve $P$ over a number field $E$ containing $i$,
with a finite \'etale map to an open subset of the affine $z$-line
and a local analytic section of this map near $x$. Fix
an affine chart containing the chosen lift of $x$.
There are scales $K\to\infty$, algebraic points $b_K$ on the
chart and two packets of embeddings of $E(b_K)$ over $E$ with
the following properties. Both packets stay on the section
and converge uniformly to the chosen lift. With $\delta$ the
smaller mass among all embeddings and $h$ the height on the
chart, for some fixed $\alpha<1$ we have
\[
                  1+h(b_K)+\log K\le\delta K^\alpha .
\]
In the first packet $|z-x|=o(e^{-cK})$ for every fixed $c>0$.
In the second packet $|z-x|\ge 1/\log K$.
\end{lemma}

\begin{proof}
Choose $a_j\in\Q(i)$ tending to $2x$ and write
\[
     y_j=a_j-x,\qquad f_j(z)=z(a_j-z),\qquad w_j=f_j(x).
\]
Then $y_j\ne x$ and $y_j\to x$. Each $w_j$ is transcendental.
For fixed $j$ the composite $P\to\mathbb A^1_z\to\mathbb A^1_w$
is a geometrically connected finite \'etale cover of fixed
degree $d$ after restriction to a suitable open in the target.
The excluded values are algebraic. Over $w_j$ there are two
different sheets through the chosen lifts of $x$ and $y_j$,
for $j$ large. We may also remove the images of the finitely many
points outside the fixed affine chart. For each fixed $j$ and
all large $M$, the disk $|w-w_j|<e^{-M}$ lies in the resulting
open and the two inverse branches lift through the given section.

\smallskip\noindent\emph{A uniform exponent.}
Apply the polynomial bound on a polydisk in
\cite[Lemma~2.4]{Mon} to the fixed point $x$ on the line.
For some $\xi_0\in(0,1)$ along a sequence $M\to\infty$, there
is no nonzero $Q\in\Z[z]$, $\deg Q\le D'$, $D'\ge1$, with
\[
 \log\|Q\|_{\rm c}\le D'M^{\xi_0},\qquad
 \log\sup_{|z-x|\le e^{-2M}}|Q(z)|\le-D'M^{1-\xi_0}.
\]
Here $\|\cdot\|_{\rm c}$ is the maximum absolute coefficient.
Choose $0<\xi<\min(\xi_0,1/2)$. For every sufficiently large
fixed $j$ the same exclusion holds at $w_j$ with exponent
$\xi$ for all sufficiently large $M$ in this sequence.
Indeed, otherwise let $P_0$ be an offending integer polynomial
of degree at most $D$. Write $a_j=b/c$ with $b\in\Z[i]$ and
$c$ a positive integer. The product
\[
     Q(z)=c^{2D} P_0(z(a_j-z)) P_0(z(\overline{a_j}-z))
\]
is a nonzero integer polynomial of degree at most $4D$.
Its log coefficient norm is at most $2DM^\xi+O_j(D)$,
by bounding the sums of the absolute coefficients of the factors.
On $|z-x|\le e^{-2M}$ we have
$|f_j(z)-w_j|\le |z-x|(|a_j-2x|+|z-x|)\le e^{-2M}$.
The first factor has log supremum at most $-DM^{1-\xi}$,
the second at most $DM^\xi+O_j(D)$. These bounds contradict
the exclusion at $x$ with $D'=4D$ for $M$ large enough
depending on $j$, uniformly in $D$.

Fix $0<\theta<\xi$. In the proof of
\cite[Lemma~2.6]{Mon}, a small section of order $m\ge1$ would
give a nonzero integral polynomial of degree at most $2m$ with
logarithmic coefficient norm $O(m)$ and logarithmic supremum on
$|w-w_j|\le e^{-2M}$ at most
\[
       -mM^{1-\theta}+O_j(m)\le -2mM^{1-\xi}.
\]
For all sufficiently large $M$ in the sequence the coefficient
bound is at most $2mM^\xi$ as well, uniformly in $m$.
This contradicts the exclusion at $w_j$ with degree bound $2m$.
The threshold for $M$ may depend on $j$.

The simultaneous height tests of \cite[Proposition~2.1(ii),
Section~2.7]{Mon} now give, for arbitrarily large $M$, a number
$\rho\in(0,1]$ and one closed point on the cover with image $w$.
On each sheet at least a fraction $\rho/(4d)$ of the embeddings
over $E$ occur. Dividing this fraction by $[E:\Q]$ gives the
absolute mass bound. Thus
\[
       1+h(w)\le M^{1-\theta}\rho,\qquad
       \delta\ge\frac{\rho}{4d[E:\Q]} ,
\]
where the packets lie in the two prescribed sheets over
$|w-w_j|<e^{-M}$. We use the absolute logarithmic Weil height.
\par\smallskip\noindent\emph{Choice of the diagonal sequence.}
For fixed $j$, the height of the lifted point $b_K$ on
the affine chart satisfies $1+h(b_K)\le C_j(1+h(w))$.
This follows from the polynomial equations of the coordinates
over $E(w)$ and the root height bound, shrinking the target
open if needed. The two sheets have $z$-coordinates at
distance $O_j(e^{-M})$ from $x$ and $y_j$ respectively.
Fix $1-\theta<\lambda<1$ and $(1-\theta)/\lambda<\alpha<1$,
and take $K=\lceil M^\lambda\rceil$. For each $j$ take $M$
large enough to make the scales increasing, the two errors at
most $e^{-M/2}$ and
$\max\{e^{-M/2},1/\log K\}<|x-y_j|/2$. Since
$1\le M^{1-\theta}\rho$, we have
\[
 \frac{1+h(b_K)+\log K}{\delta}
 \le 4d[E:\Q](C_j+\log K)M^{1-\theta}\le K^\alpha
\]
after increasing $M$ for this $j$, since $\lambda\alpha>1-\theta$.
Now $M/K\to\infty$ gives the first rate. In the second packet,
$|z-x|\ge |x-y_j|-e^{-M/2}>1/\log K$, while $y_j\to x$.
\end{proof}

\subsection{Arithmetic subspaces and their de Rham realizations}

Let $U$ be a compatibly presented, possibly mixed, system over
a number field $E\subset\C$. Write $V$ for its Betti space, $\Lambda\subset V$ for a Betti lattice, and
$C:V_\C\to U_{\dR,\C}$ for comparison. A rational subspace
$B\subset V$ is \emph{arithmetically stable} if $B_{\Q_2}$ is
stable after a finite extension of $E$. Equivalently it is
stable under the identity component of the $2$-adic algebraic
monodromy group. Indeed, the Zariski closure of a finite-index
subgroup contains the identity component, and the preimage of
this component in the Galois group is open of finite index.

\begin{proposition}\label{lineprop}
Under \textup{(A1)--(A3)}, if a rational hyperplane $B$ is
arithmetically stable, the hyperplane $C B_\C$ is defined
over $k$.
\end{proposition}
\begin{proof}
Write $B=\ker e$ for a primitive integral Betti row $e$. If
the assertion fails, the projective row $e C^{-1}$ is not
defined over $k$. Choose $a,b\in U_{\dR}(k)$ with
$e C^{-1}b\ne0$ and
\[
                 x=-\frac{e C^{-1}a}{e C^{-1}b}
                 \quad\text{transcendental}.
\]
This is possible by taking the ratio of two coordinates.
On the constant system over the $z$-line take two algebraic
flags. One is $F_*$ with only index zero, and the other is
\[
        F_z^0=U_{\dR,\C},\qquad
        F_z^1=\C(a+zb),\qquad F_z^2=0 .
\]
The transcendence of $x$ implies that $a,b$ are linearly
independent over $k$. Thus $a+zb$ never vanishes and both
filtrations satisfy Griffiths transversality. In the Betti
marking the generator $v_z=C^{-1}(a+zb)$ satisfies
$e(v_z)=(z-x)eC^{-1}b$. We use the same notation $F_z$ for the
pullback. The dormant Hodge filtration $G$ is constant.

Take the common fixed spreading of \cite[Theorem~5.5]{Mon}
for both filtrations. Enlarge $E$ to contain $\sqrt{-1}$, to
define $a,b$ and the geometric component through the prescribed
lift, and to make the action preserve $B_{\Q_2}$ and the
completed Betti lattice $\Lambda_2=\Lambda\otimes\Z_2$. Apply
Lemma~\ref{lem:HLpackets} to this component at $x$.
The equality
$(\Lambda\cap B)\otimes\Z_2=\Lambda_2\cap B_{\Q_2}$
and saturation give a stable quotient at every finite depth.
On one sufficiently large band prescribe the two quotient sizes
for $F_z$ and $F_*$ in a single application of the comparison
theorem. In any extension used to record the measurements take
all lifts of the embeddings.

At each selected embedding subtract the size for $F_*$ from
that for $F_z$, using the same grid. The two packets give the
same limiting difference. In the first packet stability replaces
$F_z$ by $F_x$ since $v_x\ne0$ and the error is $o(e^{-cK})$
for every fixed $c>0$. The active line lies in $B_\C$,
so the difference is zero by Lemma~\ref{lem:diff}.
In the other packet the determinant of a fixed basis of $B_\C$
followed by $v_z$ is a nonzero constant times $z-x$.
The cofactors are bounded. The matrix and its inverse therefore
have norm $O(1+|z-x|^{-1})=O(\log K)$ in fixed coordinates.
Passing to moving coordinates costs at most a fixed power of $K$,
so the frame is $t$-tempered. The index of the induced active
filtration on the quotient is $1$ for $F_z$ and $0$ for $F_*$.
Lemma~\ref{lem:diff} gives a difference $2\eta\ge2\eta_0>0$,
contradicting the equality of the two limits.
\end{proof}

\begin{corollary}\label{thm:HLdr}
Assume \textup{(A1)--(A3)}. For $X/k$ smooth projective,
every rational Hodge class on $X_\C$ has de Rham realization
over $k$, with the Tate twist included in the comparison.
\end{corollary}
\begin{proof}
Regard the class as a rational row $e$ on the dual of
$H^{2p}(X)(p)$. Adjoin a unit and use the row $(e,1)$.
Corollary~\ref{cor:HLnumber} makes its kernel arithmetically
stable. Proposition~\ref{lineprop} gives the projective
de Rham row over $k$. Its final coordinate is $1$, giving
the actual de Rham row over $k$.
\end{proof}

\subsection{The full orbit at a fixed algebraic point}

For the original system over $E$ put $W=U_{\dR}\otimes_E k$.
Write $Z_C$ for the reduced $k$-Zariski closure of the comparison
point $C$ in $\operatorname{Isom}_k(V\otimes_\Q k,W)$.
By \cite[Theorem~7.3]{Mon} the identity component of the
$2$-adic algebraic monodromy group descends in Betti coordinates
to a subgroup $J\subseteq\GL(V)$ over $\Q$.

Let $\mathcal T$ be the full Tannakian subcategory generated
by $(W,V,C^{-1})$ in the category of de Rham--Betti objects
with de Rham field $k$ and rational Betti coefficients.
In particular, $\mathcal T$ is closed under subquotients. With
$\omega_B$ and $\omega_{\dR}$ its two fiber functors, put
\[
 \mathcal P=\operatorname{Isom}^{\otimes}
       (\omega_B\otimes_\Q k,\omega_{\dR}) .
\]
We use the inverse of the comparison in
\cite[Definition~6.3]{KSV}. Evaluation on the generator realizes
$\mathcal P$ as a closed subscheme of the isomorphism scheme
above. Indeed, this holds for the group by
\cite[Proposition~2.21(b)]{DM} and hence for the torsor after
trivialization over $\C$ and faithfully flat descent.

\begin{theorem}\label{orbit}
Under \textup{(A1)--(A3)}, for every such system,
\begin{equation}\label{orbitformula}
               (Z_C)_\C=C J_\C,\qquad
            \trdeg_k k(C)=\dim J .
\end{equation}
Over $k$ one has $Z_C=\mathcal P$.
\end{theorem}

\begin{proof}
The orbit bound of \cite[Theorem~7.3]{Mon} puts
$J_\C C^{-1}$ in the locus of $C^{-1}$. Inversion is an
isomorphism over $k$, so $C J_\C\subseteq (Z_C)_\C$.

Fix a column space $P=\Q^{\dim V}$ with trivial action.
Let $A_d$ be the space of polynomials of degree at most $d$
on $\Hom(P,V)$, with action
\[
                    R(g)f(B)=f(g^{-1}B).
\]
Identify $P$ with $V$ by the chosen basis when restricting
polynomials to $J$. For any isomorphism $D:V_\C\to W_\C$ the
same formula defines $R(D)$ with values in the polynomials
on $\Hom(P_\C,W_\C)$. As a representation,
\[
 A_d=\bigoplus_{j=0}^d \operatorname{Sym}^j(V^\vee\otimes P).
\]
Choose $d$
so large that the kernel $I$ of restriction to $J$ in
$A_d$ defines $J$ set-theoretically on the invertible locus.
Such $d$ exists by finite generation, clearing powers of the
determinant. The stabilizer of $I$ is exactly $J$. Indeed
$J$ preserves $I$, and for a stabilizing $g$ evaluation at the
identity gives $f(g^{-1})=0$ for every $f\in I$.

If $I=0$, then $J=\GL(V)$ and the orbit inclusion already
gives $(Z_C)_\C=CJ_\C$. Otherwise put $r=\dim I$.
The Pl\"ucker line $\ell=\bigwedge^r I$ has the same stabilizer
as $I$, since $I=\{u\in A_d:u\wedge\ell=0\}$. Regard $\ell$
as a line of linear forms on
\[
                         U'=\bigwedge^r(A_d^\vee).
\]
The rational symmetrizers and antisymmetrizers realize $U'$ as
a direct summand of a sum of tensor powers of the original
system, including the unit. These projectors are compatible
in all three realizations. The hyperplane annihilated by
$\ell$ is arithmetically stable because $\ell$ is $J$-stable.
By Proposition~\ref{lineprop} its de Rham image and hence the
annihilator line $\ell_{\dR}$ are defined over $k$. In bases,
comparison on $U'$ is $(\bigwedge^r R(C))^{-t}$, so
$\ell_{\dR}=(\bigwedge^r R(C))\ell$.

The closed condition on an isomorphism $D$ that
$(\bigwedge^r R(D))\ell=\ell_{\dR}$ is defined over $k$ and
holds at $C$. By the stabilizer calculation it is equivalent
over $\C$ to $C^{-1}D\in J_\C$. This proves the reverse
inclusion. Since $k(Z_C)=k(C)$ via evaluation at the generic
point $C$, the dimension formula follows.

The closed $k$-subscheme $\mathcal P$ contains $C$ and hence
$Z_C$. If $I\ne0$, the pair of lines $\ell,\ell_{\dR}$ is a
subobject of the tensor construction dual to $U'$. Every tensor
isomorphism preserves it and therefore satisfies the same line
condition. If $I=0$, the orbit is already the whole isomorphism
space. This proves equality on complex points in both cases.
The torsor is smooth in characteristic zero, and $Z_C$ is
geometrically reduced since $k$ is perfect. Equality thus holds
as schemes over $\C$ and descends to $k$.
\end{proof}

After inversion, the period locus is therefore both the
subtorsor it generates in the sense of \cite[Definition~2.3]{BC}
and the functorial torsor of \cite[Definition~6.3]{KSV}.
The latter respects all subobjects. For a semisimple generated
category it can also be described by the invariant tensor
equations of \cite[Definition~2.4]{BC}, as explained after
\cite[Definition~6.3]{KSV}.

For a rational subspace $B$ of a tensor construction,
its de Rham image is defined over $k$ if and only if $B$ is
$J$-stable. Indeed, if the image is defined over $k$, the
condition of carrying $B$ to that image holds on the whole
locus $CJ_\C$. Conversely, if $B$ is $J$-stable, the induced
map to the Grassmannian is constant there, and evaluation at a
$k$-point of $Z_C$ gives a $k$-rational image.

\subsection{Descent in the total de Rham bundle}
\begin{corollary}\label{cor:HLtotal}
Assume \textup{(A1)--(A3)}. Let $f:\mathcal X\to T$ be a
smooth projective family over a $k$-variety $T$. Fix a lattice
in $R^{2p}f_*\Q(p)$ preserved by monodromy and a flat rational
polarization. For a fixed denominator bound and a fixed
polarization norm, every irreducible component of the locus of
rational Hodge classes in the total de Rham bundle is defined
over $k$. The same holds for weight-zero tensor constructions
on smooth projective cohomology with Tate twists.
\end{corollary}

\begin{proof}
First suppose that $T$ is smooth and quasi-projective.
For a denominator bound $D$ and squared norm $c$, take, for
each $1\le m\le D$, the integral locus of squared norm $m^2c$
and divide the classes by $m$. The norm is locally constant
on the space of pairs, so \cite[Theorem~1.1]{CDK} gives finitely
many algebraic components, finite over $T_\C$. Fix one
$m$ and an irreducible component $A$ of the integral space of
pairs of squared norm $m^2c$. Let $Y$ be its image in the base.
Theorem~\ref{thm:HL} gives a $k$-model of $Y$ (the zero class
gives the zero section). Choose a smooth dense $k$-open
$S\subseteq Y$. At a general complex point of $S$ a local
branch of $A$ gives, after division by $m$, a flat Hodge class.
Its continuation on the universal cover of $S(\C)$ remains
Hodge by analyticity and has finite orbit by positivity.

As in Corollary~\ref{cor:MS}, pass to a connected finite
\'etale cover $S'\to S$ over $k$ fixing the class.
By global invariant cycles and the splitting in the proof of
Corollary~\ref{cor:MS}, a Hodge class $w$ on a smooth projective
compactification over $k$ of $\mathcal X\times_T S'$ restricts
to the given class on one fiber and hence, by flatness, on every fiber
with that continuation. By Corollary~\ref{thm:HLdr} its
de Rham realization is defined over $k$. The restriction
map from the constant de Rham bundle of the compactification
to the relative de Rham bundle over $S'$ is algebraic over
$k$, by functoriality applied to the family of inclusions.
The closure of the image of this section in the original bundle
is therefore defined over $k$. To see that it is the required
image, consider the analytic map from $A^{\mathrm{an}}$ to the
bundle given by its tautological class divided by $m$. This map is proper since
$A$ is finite over the base and the bundle is separated. By
Remmert's proper mapping theorem its image is a closed
irreducible analytic set. It has dimension $\dim Y$ since it
projects onto $Y$ and $\dim A=\dim Y$. It contains the chosen
local branch of the section. The Zariski closure of the image of
the section is irreducible of the same dimension, since
$S'$ is finite over $S$. The two analytic sets thus agree by
the identity theorem. Taking the maximal images gives the
irreducible components of the locus.

For tensor words apply relative Poincar\'e duality in each
relative dimension and the K\"unneth projections on fiber
products. The identifications are algebraic over $k$ on de Rham
bundles, so the same argument gives the lifted sections of
all the summands on a common finite cover. Their direct sum
recovers the chosen class.

For general $T$ work on affine opens of its reduction. Take
a projective surjection from a disjoint union of smooth
quasi-projective $k$-varieties by resolving the components.
Relative de Rham cohomology of the smooth projective family
commutes with this base change. The induced map of total bundles
is proper and maps the locus upstairs onto the given locus.
Its finitely many component images are closed and defined over
$k$. Their maximal members give the desired components on each
open, and taking closures proves the assertion.
\end{proof}

\subsection{The cycle problem in de Rham--Betti form}

Let $Y/E$ be smooth projective over a number field in $\C$.
Set $V=H^{2p}(Y_\C,\Q)(p)$ and
\[
 \mathcal D^p(Y)=\{v\in V:Cv\in V_{\dR}(k)\}.
\]
Here $V_{\dR}$ denotes the corresponding de Rham space and
the twist is included in $C$. Denote the space of classes
in $V_{\Q_2}$ fixed over some finite extension of $E$ by
$\mathcal T^p_2(Y)$.

\begin{corollary}\label{dRBcycle}
Under \textup{(A1)--(A3)}, one has
\[
                  \mathcal D^p(Y)\otimes_\Q\Q_2
                         =\mathcal T^p_2(Y).
\]
In particular surjectivity of \eqref{cycle2} for $Y$ over all
finite extensions of $E$ is equivalent to the assertion that
every class in $\mathcal D^p(Y)$ is a rational combination
of classes of algebraic cycles on $Y_k$.
\end{corollary}

\begin{proof}
A rational vector $v$ belongs to $\mathcal D^p(Y)$ precisely
when it is fixed by $J$. Indeed $Cv$ is defined over $k$ if and
only if $D\mapsto Dv$ is constant on $(Z_C)_\C$, by evaluating
at a $k$-point for the reverse implication. Apply
Theorem~\ref{orbit}. Taking invariants commutes with extension
of scalars since it is the kernel of the difference of the
coaction and the trivial coaction. The identity component fixes
precisely the potentially invariant vectors. This proves the
displayed equality. Surjectivity over all finite extensions
then gives the rational span assertion by the quotient-space
argument of Corollary~\ref{cor:HLTate}.

Conversely, for any finite extension $E'/E$, write an
$E'$-invariant class as a finite $\Q_2$-linear combination of
cycle classes over $k$. Choose a common finite Galois field
of definition $L/E'$ for the cycles and put $p_L:Y_L\to Y_{E'}$.
Replacing each cycle $Z$ by $[L:E']^{-1}(p_L)_*Z$ averages its
geometric class over $\operatorname{Gal}(L/E')$. The average
of the given invariant is the invariant itself.
\end{proof}

\smallskip\noindent\emph{Conjugation fixing the algebraic numbers.}
Under the same inputs, for any smooth projective $X/\C$
and $\tau\in\operatorname{Aut}(\C/k)$, the de Rham conjugate
of a rational Hodge class is rational Hodge on $X^\tau$.
Use the expression $i^*w$ of Corollary~\ref{cor:MS}.
By Corollary~\ref{thm:HLdr}, $w_{\dR}$ is fixed by $\tau$,
so the conjugate is the realization of $(i^\tau)^*w$.
For an automorphism acting nontrivially on $k$ one would
also have to control the conjugate of $w_{\dR}$.

\section{Tate classes, Hodge classes and period dimensions}
\label{sec:equiv}

For $X$ smooth projective over $k$ put
$H_X=\bigoplus_j H^j(X_\C,\Q)\oplus\Q(1)$.
Use the de Rham realization over $k$ and write $C_X$
for its full comparison matrix. The Tate summand makes the
twists explicit. Consider the numerical assertion
\begin{equation}\label{hper}
                \trdeg_k k(C_X)=\dim\MT(H_X).
\end{equation}
The group on the right is defined by rational Hodge tensors.
A motivic interpretation would require a separate identification
with the relevant motivic Galois group.
\pagebreak[3]

\begin{theorem}\label{equiv}
Under \textup{(A1)--(A3)}, the following are equivalent.
\begin{enumerate}
\item The cycle maps \eqref{cycle2} are surjective for all
smooth projective varieties over number fields in every
codimension.
\item The rational Hodge conjecture holds over $\C$, and
\eqref{hper} holds for all smooth projective $X/k$.
\end{enumerate}
If these conditions hold, the full period locus for $H_X$ is
$C_X\MT(H_X)_\C$, cut out by the comparisons of algebraic
cycle tensors on powers of $X$ and the structural tensor maps.
These maps include the projections to the cohomological degrees
and to the Tate summand, the unit and evaluation maps, and the
K\"unneth and Poincar\'e duality identifications. Comparison
on powers is induced by tensor products.
For a disconnected $X$ these identifications are taken on
products of components, viewed as open and closed in the powers.
\end{theorem}

\begin{proof}
Assume (1). Applying Corollary~\ref{cor:HLTate} for each $p$
gives the rational Hodge conjecture. Choose a model of $X$
over a finite Galois extension of $\Q$ large enough that its
$2$-adic algebraic monodromy group is connected, hence equal
to $J_{\Q_2}$.

By \cite[Theorem~1 and Remark~(i)]{Moonen} the cohomology
representations are semisimple. In Moonen's proof the model
is viewed as a $\Q$-scheme. Its powers split after
finite extension into disjoint unions of products of conjugate
components. Condition~(1) supplies the Tate assertion on each
product over every further finite extension, as required by
the determinant-line argument. The direct sum
with the Tate line is still semisimple, so $J_{\Q_2}$ and hence
$J$ are reductive.

Corollary~\ref{cor:HLMT} gives $J\subseteq\MT(H_X)$ after
extension to $\Q_2$, hence over $\Q$. Conversely, decompose a
$J_{\Q_2}$-invariant tensor into its K\"unneth components as in
the proof of that corollary. Over a finite extension separating
the components, each term lies in a group $H^a(P)(r)$ for a
product $P$ of components. At a place of good reduction of
residue cardinality $q$ and residue characteristic different
from $2$, geometric Frobenius has eigenvalues of absolute value
$q^{(a-2r)/2}$ by the Weil conjectures. A nonzero invariant
forces $a=2r$.
Condition~(1) therefore expresses each term as a $\Q_2$-linear
combination of algebraic cycle classes. These are fixed by
$\MT(H_X)_{\Q_2}$.

To recover $J$, use $A_d$ and $I$ from the proof of
Theorem~\ref{orbit}. Reductivity gives a $J$-equivariant
projection $A_d\to I$. Viewed as an endomorphism of $A_d$,
this projection is a $J$-invariant tensor in a direct summand
of a sum of tensor words. Hence $\MT(H_X)$ fixes the projection
and preserves its image $I$. The stabilizer calculation gives
$\MT(H_X)\subseteq J$. Thus $J=\MT(H_X)$, and \eqref{hper}
and the period locus formula follow from \eqref{orbitformula}.
For the last description, every rational Hodge tensor is
represented by algebraic cycles on the requisite powers.
If a cycle is initially defined over $\C$, spreading its
finitely many components over a connected smooth base over
$k$ and specializing at a $k$-point preserves its Betti class
on the constant variety. This follows from flatness after
shrinking and local constancy of the fiber cycle classes.
For an isomorphism $D$ respecting the structural maps, the
cycle equations say precisely that $C_X^{-1}D$ fixes the
corresponding Betti tensors. These tensors span the Hodge
tensors under the identifications above, so the common locus
is $C_X\MT(H_X)_\C$.

Conversely assume (2). By \eqref{hper} and
Theorem~\ref{orbit}, $\dim J=\dim\MT(H_X)$. The closed
inclusion of Corollary~\ref{cor:HLMT} is therefore an equality
since both groups are connected. In particular every invariant in
$H^{2p}(X_{\bar E},\Q_2(p))$ for a number field model over $E$
is fixed by $\MT(H_X)_{\Q_2}$. The invariants are therefore
contained in the scalar extension of the rational Hodge
classes, since taking invariants of an algebraic representation
commutes with extension of scalars. By the assumed Hodge
conjecture and the preceding specialization argument these
are spanned by classes of cycles over $k$. Over a common
finite Galois extension of $E$ defining those cycles, the
normalized trace argument of Corollary~\ref{dRBcycle} gives
cycles over $E$ representing the invariant with $\Q_2$
coefficients. This proves surjectivity of \eqref{cycle2}.
\end{proof}

The reduction in Theorem~\ref{thm:mainH} preserves codimension
and uses only \textup{(A1)--(A2)}. The equivalence uses
\textup{(A3)} as well and leaves unconditional surjectivity of
\eqref{cycle2} open.

\smallskip\noindent\textit{AI disclosure.}
GPT-6.3 Astra (OpenAI) supplied the proof. The authors revised
and formalized it.

\end{document}